\documentclass[12pt]{article}
\usepackage{amssymb}
\usepackage{latexsym,bm}
\usepackage{graphicx}
\usepackage{amsmath}
\usepackage{mathrsfs}
\usepackage{amscd,amsthm,xcolor}
\usepackage{tikz}

\usepackage{epstopdf}

\date{}
\newcounter{mathitem}

\newcommand{\dor}{\operatorname{do}}
\newcommand{\ido}{\operatorname{ido}}

\title{Inner chords of detours in graphs}
\author{Xingzhi Zhan\thanks{E-mail address: \texttt{zhan@math.ecnu.edu.cn}}\\[6pt]
\small Department of Mathematics, East China Normal University, Shanghai 200241, China}
\date{23 December 2026}

\begin{document}
\maketitle
\begin{abstract}
A longest path in a graph is called a detour. A chord of a path $P$ is
an inner chord if both its endpoints are internal vertices of $P$.
Some $3$-connected graphs contain a detour without inner chords, but
every detour in a $3$-connected graph with minimum degree at least $4$
has an inner chord. For integers $d\ge4$ and $n\ge d+1$, we determine
the minimum number of inner chords of $P$ over all pairs $(G,P)$ in
which $G$ is a $3$-connected graph of order $n$ with minimum degree
 $d$ and $P$ is a detour of $G$. We also characterize the
connected graphs of minimum degree at least two that contain a
detour without inner chords.
\end{abstract}


\vskip 3mm

\vskip 8mm

\section{Introduction}

We consider finite simple graphs and use standard terminology. The {\it order} of a graph is its number of vertices, and the
{\it size} is its number of edges. We denote by $V(G)$, $E(G)$, $\kappa(G)$, $\delta(G)$ and $e(G)$ the vertex set, edge set, connectivity, minimum degree
and size of a graph $G$, respectively. A longest path in a graph $G$ is called a {\it detour} of $G$, and a longest cycle is called a {\it cummerbund}.
A {\it chord} of a path $P$ is an edge whose endpoints lie on $P$ but which does not belong to $E(P)$. A chord is an {\it inner chord} if both its endpoints
are internal vertices of $P$, and a {\it boundary chord} otherwise. It seems that these two terms first appeared in \cite[p.~88]{z2024}. Detours and
cummerbunds are closely related \cite{z2026}.

We denote the degree of a vertex $v$ in $G$ by $d_G(v)$ and its
neighborhood by $N_G(v)$. For vertices $x$ and $y$, an $(x,y)$-path is a path with endpoints $x$ and $y$.

Let $P$ be a detour of order at least
three with endpoints $x$ and $y$. Since $N_G(x)\cup N_G(y)\subseteq V(P)$,
the number of boundary chords of $P$ is $d_G(x)+d_G(y)-2$ if
$xy\notin E(G)$ and $d_G(x)+d_G(y)-3$ otherwise.

Some $3$-connected graphs contain a detour without inner chords, but
every detour in a $3$-connected graph with minimum degree at least $4$
has an inner chord. For integers $d\ge4$ and $n\ge d+1$, we will determine
the minimum number of inner chords of $P$ over all pairs $(G,P)$ in
which $G$ is a $3$-connected graph of order $n$ with minimum degree
exactly $d$ and $P$ is a detour of $G$. We also characterize the
connected graphs of minimum degree at least two that contain a
detour without inner chords.

A longest induced path in $G$ is an {\it induced detour}. The
{\it detour order} $\dor(G)$ and the {\it induced detour order}
$\ido(G)$ are the orders of a detour and an induced detour in
$G$, respectively.

{\bf Notation.} We denote the number of inner chords of a path $P$ in a graph $G$ by $\operatorname{ic}_G(P)$.

The main results are as follows.

\vskip 3mm
{\bf Theorem 1.} {\it
For integers $d$ and $n$ with $d\ge4$ and $n\ge d+1$, let $f(d,n)$ be the minimum
of $\operatorname{ic}_G(P)$ over all detours $P$ of all $3$-connected graphs $G$ of
order $n$ and minimum degree exactly $d$. Then
$$
 f(d,n)=\min\{(d-1)(d-2),\,1+\lceil(d-4)(n-2)/2\rceil\}.
$$
}

{\bf Remark 1.} Let $A=(d-1)(d-2)$ and $B=1+\lceil(d-4)(n-2)/2\rceil$.
Then $f(d,n)=\min\{A,B\}$ and
$$
\begin{aligned}
 B<A &\quad\Longleftrightarrow\quad (d-4)(n-2d-4)\le 8,\\
 A=B &\quad\Longleftrightarrow\quad (d-4)(n-2d-4)\in\{9,10\}.
\end{aligned}
$$
Thus $A=B$ precisely when
$$
 (d,n)\in\{(5,23),(5,24),(6,21),(7,21),(9,24),(13,31),(14,33)\}.
$$
In particular, for $d\ge13$, we have $f(d,n)=B$ if $n\le2d+4$
and $f(d,n)=A$ if $n\ge2d+5$.

{\bf Remark 2.} Among $3$-connected Hamiltonian graphs of order $n$ and minimum
degree $d\ge 4$, the minimum number of inner chords in a detour is
$$
1+\lceil (d-4)(n-2)/2\rceil.
$$
This follows from the proof of Lemma 5 in Section 2.

We now characterize the connected graphs of minimum degree at least
two that contain a detour without inner chords. We first consider
graphs of minimum degree at least three and then graphs of
connectivity two or one.

\vskip 1mm
{\bf Theorem 2.} {\it Let $G$ be a connected graph of order $n$ with
$\delta(G)\ge3$. Then $G$ has a detour without inner chords if and only
if $\ido(G)=n-2$. In this case $G$ is Hamiltonian and
$\kappa(G)=\delta(G)=3$.}

\vskip 2mm
{\bf Theorem 3.} {\it
Let $G$ be a graph of connectivity $2$, and let $p=\dor(G)$ and $q=\ido(G)$.
Then $G$ has a detour without inner chords if and only if one of
the following conditions holds.
\begin{enumerate}
\setlength{\itemsep}{3pt}
\item[(i)] $p=q+1$.
\item[(ii)] $p=q+2$ and some induced detour either has an
endpoint of degree at least three or has endpoints at distance at
least three in $G$.
\end{enumerate}
The graphs in {\rm (i)} are precisely those obtained from a cycle
by adding zero or more chords all incident with a single vertex.
If $G$ has a detour without inner chords, then $\delta(G)=2$.
}

\vskip 2mm
{\bf Theorem 4.} {\it
Let $G$ be a graph of connectivity $1$ and minimum degree at least $2$.
Let $p=\dor(G)$ and $q=\ido(G)$. Then
$$
p\ge q+2,
$$
with equality if and only if $G$ contains a detour without inner chords.
}

\vskip 2mm
It is easy to handle the case $\kappa(G)=\delta(G)=1$, which we omit since the result is inelegant.

In Section 2 we give proofs of these results.

\section{Proofs}

A graph is {\it traceable} if it has a Hamilton path and
{\it nontraceable} otherwise. Let $K_{s,t}$ denote the complete
bipartite graph with partite sets of cardinalities $s$ and $t$.

The two terms in the formula in Theorem 1 are the sharp lower bounds
for nonspanning and spanning detours, respectively. A nonspanning
detour can occur only when $n\ge2d+2$. We prove Theorem 1 after
Lemma 6.

{\bf Lemma 5.} {\it
Let $d$ and $n$ be integers with $d\ge 4$ and $n\ge d+1$.
Among traceable $3$-connected graphs of order $n$ and minimum degree $d$,  the minimum number
of inner chords in a detour is $1+\lceil(d-4)(n-2)/2\rceil$.
}

{\bf Proof.} Let $N=n-2$ and $q=d-2$. In any such graph $G$, every
detour $P$ is a Hamilton path. If $x,y$ are its endpoints, then
$H=G-\{x,y\}$ has minimum degree at least $q$. Exactly $N-1$ edges
of $H$ lie on $P$, so
$$
 \operatorname{ic}_G(P)=e(H)-N+1\ge\lceil qN/2\rceil-N+1
 =1+\lceil(d-4)(n-2)/2\rceil.
$$

For equality, let $U=\{u_0,\ldots,u_{N-1}\}$ and take distinct
$x,y$ outside $U$. Let $r=\lfloor q/2\rfloor$ and $s=\lfloor N/2\rfloor$.
Taking subscripts modulo $N$, define
$$
\begin{aligned}
 E_1&=\{u_i u_{i+j}\mid 0\le i<N,\ 1\le j\le r\},\\
 E_2&=\begin{cases}
 \varnothing, & \text{if $q$ is even},\\
 \{u_i u_{i+s}\mid 0\le i<N-s\}, & \text{if $q$ is odd}.
 \end{cases}
\end{aligned}
$$
Define $G$ by
$$
\begin{aligned}
 V(G)&=U\cup\{x,y\},\\
 E(G)&=E_1\cup E_2\cup\{xy\}\cup
       \{zu\mid z\in\{x,y\},\ u\in U\}.
\end{aligned}
$$

Let $H=G[U]$. Since $2\le q<N$, we have $1\le r<N/2$. The
neighbors of $u_i$ in $(U,E_1)$ are the $2r$ distinct vertices
$u_{i\pm j}$, $1\le j\le r$. If $q$ is even, $H$ is $q$-regular.
If $q$ is odd, then $2r=q-1$ and $r<s$, so $E_1\cap E_2=\varnothing$.
The index sets $\{0,\ldots,N-s-1\}$ and $\{s,\ldots,N-1\}$ have
union $\{0,\ldots,N-1\}$. Their intersection is empty for even
$N$ and is $\{s\}$ for odd $N$. Thus every vertex of $H$ has
degree $q$, except that $d_H(u_s)=q+1$ when $qN$ is odd.
Hence $\delta(H)=q$ and $e(H)=\lceil qN/2\rceil$.

We have $|G|=N+2=n$ and $\delta(G)=q+2=d$. For any
$S\subseteq V(G)$ with $|S|\le2$, either $G-S$ contains at
least one of the universal vertices $x,y$ or $G-S=H$. Since
$r\ge1$, the graph $H$ contains the Hamilton cycle
$u_0u_1\cdots u_{N-1}u_0$. Thus $G$ is $3$-connected.
The Hamilton path $P=xu_0u_1\cdots u_{N-1}y$
is a detour and attains equality in the bound above, since
$\operatorname{ic}_G(P)=e(H)-N+1=\lceil qN/2\rceil-N+1$.
\hfill$\Box$

\begin{samepage}
{\bf Lemma 6.} {\it
Let $G$ be a nontraceable $3$-connected graph of order $n$ and
minimum degree $d\ge3$. Then $n\ge2d+2$, and every detour $P$
of $G$ satisfies
$$
 \operatorname{ic}_G(P)\ge (d-1)(d-2),
$$
with equality if and only if $G\cong K_{d,n-d}$.}
\end{samepage}

{\bf Proof.}
Let $P$ be a detour of $G$ with endpoints $x$ and $y$. Let
$W=V(P)$ and $H=G[W]$.
Since $G$ is connected and $W\ne V(G)$, there is an edge $zw_1$
with $z\notin W$ and $w_1\in W$. If $H$ had a Hamilton cycle
$w_1w_2\cdots w_pw_1$, then $zw_1w_2\cdots w_p$ would be a path
longer than $P$. Thus $H$ is non-Hamiltonian. In particular, the
endpoints of every Hamilton path of $H$ are nonadjacent. Since
$P$ was arbitrary, the endpoints of every detour of $G$ are nonadjacent.

A vertex of $H$ is {\it attainable} if it is an endpoint of a
Hamilton path of $H$. Since each such path is a detour of $G$,
every attainable vertex has all its neighbors in $W$.
By $3$-connectivity, each component of $G-W$ has at least three
distinct neighbors in $W$, all of which are unattainable.

For any vertex sequence $A$, denote its reversal by $\overline A$.
Let $Q=u_0u_1\cdots u_\ell$ be a path in $G$ and suppose that
$u_0u_s\in E(G)$, where $1\le s\le\ell$.
Let $A=u_0\cdots u_{s-1}$ and $B=u_s\cdots u_\ell$. A {\it rotation} of
$Q=AB$ at $u_0$ about $u_s$ replaces $u_{s-1}u_s$ by $u_0u_s$ and gives
$$
 Q'=\overline A\,B=u_{s-1}\cdots u_0\,u_s\cdots u_\ell.
$$
Thus $V(Q')=V(Q)$ and $Q'$ is a $(u_{s-1},u_\ell)$-path.
In particular, $Q'=Q$ when $s=1$.
A rotation at $u_\ell$ is defined by
applying the same operation to $\overline Q$.
We may write the resulting path in either orientation.

Orient $P$ from $x$ to $y$. For each $w\in N_G(x)$, let $w^-$
be its predecessor on $P$. A rotation of $P$ at $x$ about $w$
gives a Hamilton $(w^-,y)$-path of $H$, so $w^-y\notin E(G)$.
Hence $\{w^-\mid w\in N_G(x)\}$ and $N_G(y)$ are disjoint
subsets of $W\setminus\{y\}$. Consequently,
$$
 2d\le d_G(x)+d_G(y)\le |W|-1\le n-2.
$$
Let $m=\operatorname{ic}_G(P)$ and $T=(d-1)(d-2)$. We shall
prove that $m\le T$ implies $G\cong K_{d,n-d}$ and $m=T$.
Assume $m\le T$. We first show that $H\cong K_{d,d+1}$.

{\it Case 1. $d=3$.}
Write $P=xv_1\cdots v_hy$ and let $\langle h\rangle=\{1,\ldots,h\}$. Define
$$
\begin{aligned}
 X&=\{i\in\langle h\rangle\mid xv_i\in E(G)\},\qquad
 Y=\{i\in\langle h\rangle\mid yv_i\in E(G)\},\\
 F&=\{i\in\langle h\rangle\mid v_i\text{ is incident with an inner chord of }P\}.
\end{aligned}
$$
Since $m\le2$, we have $|F|\le4$. If $v_i$ is attainable, then
$d_H(v_i)=d_G(v_i)\ge3$. As $d_P(v_i)=2$, at least one chord
of $P$ is incident with $v_i$. If none is a boundary chord,
then $i\in F$.

\begin{samepage}
Let $L_0$ consist of all $i\in\langle h\rangle$ such that $i+1\in X$, together
with $1$ if $X$ contains two consecutive integers. Similarly, let
$M_0$ consist of all $j\in\langle h\rangle$ such that $j-1\in Y$, together with
$h$ if $Y$ contains two consecutive integers. Let
$$
 L=L_0\setminus(X\setminus\{1\}),\qquad
 M=M_0\setminus(Y\setminus\{h\}).
$$
\end{samepage}
Consider the path $P=xv_1\cdots v_hy$ and let $i,j\in\langle h\rangle$.
If $i+1\in X$, a rotation
of $P$ at $x$ about $v_{i+1}$ replaces $v_iv_{i+1}$ by $xv_{i+1}$.
If $j-1\in Y$, a rotation of $P$ at $y$ about $v_{j-1}$ replaces
$v_{j-1}v_j$ by $v_{j-1}y$. The respective Hamilton paths of $H$ are
$$
\begin{aligned}
 P_i&=v_i\cdots v_1\,x\,v_{i+1}\cdots v_h\,y &&(i+1\in X),\\
 Q_j&=x\,v_1\cdots v_{j-1}\,y\,v_h\cdots v_j &&(j-1\in Y).
\end{aligned}
$$
If $s,s+1\in X$, delete $x$ from $P$ and replace $v_sv_{s+1}$
by $v_sxv_{s+1}$. If $t,t+1\in Y$, delete $y$ from $P$ and
replace $v_tv_{t+1}$ by $v_tyv_{t+1}$.
These two replacements yield, respectively, a Hamilton $(v_1,y)$-path
and a Hamilton $(x,v_h)$-path of $H$.
$$
\begin{aligned}
 &v_1\cdots v_s\,x\,v_{s+1}\cdots v_h\,y &&(s,s+1\in X),\\
 &x\,v_1\cdots v_t\,y\,v_{t+1}\cdots v_h &&(t,t+1\in Y).
\end{aligned}
$$
Thus $H$ has a Hamilton $(v_i,y)$-path for every $i\in L_0$ and
a Hamilton $(x,v_j)$-path for every $j\in M_0$. Since the endpoints
of a Hamilton path of $H$ are nonadjacent, we have
$$
 L_0\cap Y=M_0\cap X=\varnothing.
$$
In particular, $k\in Y$ implies $k+1\notin X$. By the definitions
of $L$ and $M$, no boundary chord of $P$ is incident with a vertex
$v_i$ for $i\in L\cup M$, since $xv_1,v_hy\in E(P)$. Hence
$L\cup M\subseteq F$.

Let $P[i,j]=v_i\cdots v_j$ if $i\le j$, and let
$P[i,j]$ be the empty sequence if $i>j$. We claim that no inner
chord $v_iv_j$ of $P$ satisfies $i\in L_0$, $j\in M_0$ and $i<j$.
Suppose such a chord exists. Then $j\ge i+2$. Perform the rotation
at $x$ if $i>1$ and the rotation at $y$ if $j<h$. If both
rotations are performed, the resulting Hamilton $(v_i,v_j)$-path is
$$
 \overline{P[1,i]}\,x\,P[i+1,j-1]\,y\,\overline{P[j,h]}.
$$
Since $1\in X$ and $h\in Y$, we have $1\in L_0$ if and only if
$X$ contains two consecutive integers, and $h\in M_0$ if and only if
$Y$ contains two consecutive integers.
If $i=1$, delete $x$ and replace $v_sv_{s+1}$ by $v_sxv_{s+1}$
with $s,s+1\in X$. If $j=h$, delete $y$ and replace
$v_tv_{t+1}$ by $v_tyv_{t+1}$ with $t,t+1\in Y$.
Indeed, $k\in Y\Rightarrow k+1\notin X$ implies $s\ne j-1$ if
$i=1$ and $j<h$, $t\ne i$ if $i>1$ and $j=h$, and $s\ne t$
if $i=1$ and $j=h$. Thus each edge to be replaced is present,
possibly in the reverse order. In every case $H$ has a Hamilton
$(v_i,v_j)$-path, contrary to $v_iv_j\in E(G)$.

We claim that $|L|,|M|\ge2$. Partition $X$ into maximal intervals of
consecutive integers. If $s>1$ is the least element of such an
interval, then $s-1\in L$. Also, $1\in L$ if any interval has
at least two elements. Since $1\in X$ and $|X|\ge3$, it follows
that $|L|\ge2$ unless $X=\{1,\ldots,b\}$ for some $b$. The same
argument with $P$ reversed gives $|M|\ge1$ in all cases.

Suppose $X=\{1,\ldots,b\}$. Then $\{1,\ldots,b-1\}\subseteq L_0$,
so none of $v_1,\ldots,v_{b-1}$ is adjacent to $y$ or to a vertex
outside $W$. By $3$-connectivity, at least two inner chords join
$\{v_1,\ldots,v_{b-1}\}$ to $\{v_{b+1},\ldots,v_h\}$. Otherwise
deleting $v_b$ and at most one further vertex would separate $x$
from $y$. Since $m\le2$, these are all the inner
chords. But $Y\subseteq\{b,\ldots,h\}$, so
$\varnothing\ne M\subseteq\{b+1,\ldots,h\}$. By the preceding
restriction on inner chords, neither chord is incident with any
$v_j$ for $j\in M$, contrary to $M\subseteq F$. Thus $|L|\ge2$,
and by symmetry $|M|\ge2$.

Suppose $L\cap M=\varnothing$. Then $F=L\cup M$, $|L|=|M|=2$,
and the two inner chords form a matching. Let $i=\min L$ and let
$v_iv_j$ be the inner chord incident with $v_i$. If $j<i$, then
$j\in M$, so $j\notin X$ and $j+1\notin X$ (otherwise $j\in L$).
Since $i>1$, we have $i+1\in X$. Rotating $P_i$ at $v_i$ about
$v_j$ gives the Hamilton $(v_{j+1},y)$-path
$$
 P[j+1,i]\,\overline{P[1,j]}\,x\,P[i+1,h]\,y.
$$
This path shows that $v_{j+1}$ is attainable. Its endpoints
are nonadjacent, so $j+1\notin Y$. Since also $j+1\notin X$, no
boundary chord of $P$ is incident with $v_{j+1}$.
Since $j+1<i$, we have $j+1\in F\setminus L=M$.
As $j+1<h$, this implies $j\in Y$, contrary to $j\in M$ and $j<h$.

Thus $j>i$, and the restriction on inner chords implies $j\in L$.
If $i>1$, then $i+1,j+1\in X$.
First rotate $P_j$ at $v_j$ about $v_i$. Then rotate the resulting
path at $v_{i+1}$ about $x$. The two paths obtained, in order, are
$$
\begin{aligned}
 &P[i+1,j]\,\overline{P[1,i]}\,x\,P[j+1,h]\,y,\\
 &P[1,i]\,\overline{P[i+1,j]}\,x\,P[j+1,h]\,y.
\end{aligned}
$$
The second path implies that $v_1$ is attainable and $1\notin Y$.
Since $xv_1\in E(P)$, we have $1\in F=L\cup M$, whereas
$1\notin L$ by the choice of $i$ and $1\notin M$ by definition.
Consequently $L=\{1,j\}$ and, by symmetry, $M=\{k,h\}$.
The two inner chords are $v_1v_j$ and $v_kv_h$.

Since $j\notin Y\cup M$, we have $j-1\notin Y$. As $1\in L$ and
$h\in M$, both $X$ and $Y$ contain consecutive integers. The two
edge replacements on $P[1,h]$ described above give a Hamilton
$(v_1,v_h)$-path $Q$ of $H$. Since $j\notin X\cup Y$, the
predecessor of $v_j$ on $Q$ is $v_{j-1}$. Rotating $Q$ at
$v_1$ about $v_j$ gives a Hamilton $(v_{j-1},v_h)$-path.
Hence $j-1\ne k$ since $v_kv_h\in E(G)$. Also $j-1>1$ since
$v_1v_j$ is a chord. Thus $j-1\notin F$. Since $v_{j-1}$ is
attainable and $j-1\notin Y$, we have $j-1\in X$. If some integer
in $\{1,\ldots,j-1\}$ were absent from $X$, the largest such integer
would belong to $L=\{1,j\}$, a contradiction. Thus
$\{1,\ldots,j-1\}\subseteq X$ and $k>j$ since $k\notin X$ and $k\ne j$.
Now $\{1,\ldots,j-2\}\subseteq L_0$, and $v_{j-1}$ is attainable
with $j-1\notin Y$. Thus no vertex of $\{v_1,\ldots,v_{j-1}\}$
has a neighbor outside $W$ or is adjacent to $y$. Since the only
inner chords are $v_1v_j$ and $v_kv_h$, deleting $x$ and $v_j$
separates this set from $y$, a contradiction.

Choose $a\in L\cap M$. Then $a-1\in Y$, $a+1\in X$ and
$a\notin X\cup Y$. Since $a\in F$, there is an inner chord
$v_av_b$. Reversing $P$, interchanging $x,y$ and renumbering the
internal vertices if necessary, we may assume $a<b$. Let $z=b-1$ and
$$
 A=P[1,a-1],\qquad B=P[a+1,z-1],\qquad C=P[b,h].
$$
The edges $xv_{a+1}$, $yv_{a-1}$ and $v_av_b$ give the Hamilton
paths
$$
 D_1=v_z\,\overline B\,x\,A\,v_a\,C\,y,\qquad
 D_2=v_z\,\overline B\,v_a\,C\,y\,\overline A\,x.
$$
Thus $z\notin X\cup Y$. Since $a+1\in X$, we have $z\ge a+2$.
Moreover, $v_z$ is attainable and incident with no boundary
chord of $P$. Hence there is a second inner chord $v_zv_q$,
and $F=\{a,b,z,q\}$.

We show that $q=1$. Suppose first that $q>a$. Since $v_zv_q$ is
a chord and $b=z+1$, either $q\le z-2$ or $q>b$. The predecessor
of $v_q$ on both $D_1$ and $D_2$ is $v_{q+1}$ in the former
case and $v_{q-1}$ in the latter. A rotation of each path at
$v_z$ about $v_q$ therefore gives a common initial vertex, say
$v_p$, with respective terminal vertices $y$ and $x$. Thus
$p\notin X\cup Y$ and $p\in F$. If $q\le z-2$, then $q<p<z$,
contrary to $F=\{a,b,z,q\}$. If $q>b$, then $p=q-1\in F$ implies
$q=b+1$. In this case both rotated paths have initial vertex $v_b$,
and the predecessor of $v_z$ on each is $v_{z-1}$. Rotating
both paths at $v_b$ about $v_z$ therefore gives a Hamilton
$(v_{z-1},y)$-path and a Hamilton $(v_{z-1},x)$-path.
Thus $z-1\in F$, a contradiction.

If $1<q\le a$, the predecessor of $v_q$ on $D_1$ is $v_{q-1}$.
Rotation at $v_z$ about $v_q$ gives a Hamilton $(v_{q-1},y)$-path.
Since $q-1<\min F$, the only possible chord incident with
$v_{q-1}$ is $xv_{q-1}$. Hence $q-1>1$ and $q-1\in X$. For
$s=\min(X\setminus\{1\})$ this gives $s-1<\min F$, contrary
to $s-1\in L\subseteq F$. Hence $q=1$.

Now $F=\{1,a,z,b\}$. Since $a\in L_0$, the chord $v_av_b$
implies $b\notin M_0$. As $1\notin M$ and $|M|\ge2$, we obtain
$M=\{a,z\}$. In particular $h\notin M$. Since $z\in M_0$, the
chord $v_1v_z$ implies $1\notin L_0$. Consequently neither $X$
nor $Y$ contains consecutive integers. It follows that
$$
 Y=\{a-1,z-1,h\},\qquad L=\{i-1\mid i\in X\setminus\{1\}\}.
$$
Since $L\subseteq\{a,z,b\}$, $a\in L$ and $|L|\ge2$, at least
one of $z,b$ belongs to $L$. They cannot both belong to $L$,
since $b=z+1$ and $X$ contains no consecutive integers. Thus
$X=\{1,a+1,c\}$ with $c\in\{b,b+1\}$.
If $c<h$, first rotate $P$ at $y$ about $v_{a-1}$. Then rotate the
resulting path at $x$ about $v_c$. The two paths obtained, in order,
are
$$
 x\,A\,y\,\overline{P[a,h]},\qquad
 P[c+1,h]\,y\,\overline A\,x\,\overline{P[a,c]}.
$$
Thus $v_{c+1}$ is attainable. Since $c+1>b$ and $c=\max X$, we have
$c+1\notin F\cup X$. Since $Y=\{a-1,z-1,h\}$, the only possible edge
from $v_{c+1}$ to $y$ is the path edge $v_hy$. Hence no chord of $P$
is incident with $v_{c+1}$, a contradiction. Therefore $c=h$.

Let $S=\{x,y,v_a,v_z\}$. Since the only inner chords are $v_av_b$
and $v_1v_z$, and $a,z\notin X\cup Y$, the set $S$ is independent
and the components of $H-S$ are $A,B,C$. The table lists the neighbors in $S$ of their
first and last vertices. If a path has order one, the neighborhood
in $S$ of its unique vertex is the union of the two sets in its row.
$$
\begin{array}{c|cc}
 \text{Path}&\text{First vertex}&\text{Last vertex}\\ \hline
 A&\{x,v_z\}&\{v_a,y\}\\
 B&\{v_a,x\}&\{v_z,y\}\\
 C&\{v_a,v_z\}&\{x,y\}
\end{array}
$$
Every internal vertex of any of these three paths has degree two in $H$.

Suppose one of $A,B,C$ has order at least two. The rows of the
table give all three partitions of $S$ into two pairs. Thus, by
relabeling $S$, permuting the three paths and reversing their
orientations as necessary, we may assume that the specified path
is $A=a_1\cdots a_s$, where $s\ge2$. Consider the Hamilton paths
$$
 v_a\,C\,x\,B\,v_z\,A\,y,\qquad
 v_z\,C\,y\,\overline B\,v_a\,\overline A\,x.
$$
In the first path the predecessor of $a_s$ is $a_{s-1}$, and in
the second the predecessor of $a_1$ is $a_2$. Rotations at $v_a$
about $a_s$ and at $v_z$ about $a_1$, respectively, give a
Hamilton $(a_{s-1},y)$-path and a Hamilton $(a_2,x)$-path.
Hence $a_{s-1}$ and $a_2$ are attainable and have degree at least
three in $H$. It follows that $s=2$ and both vertices of $A$
are attainable.

Thus every component of $H-S$ of order at least two consists
entirely of attainable vertices. All four vertices of $S$ are
also attainable. Since at least three vertices of $H$ are
unattainable, each of $A,B,C$ has order one. Hence $H\cong K_{3,4}$.

{\it Case 2. $d\ge4$.}
Let $\mathcal Q$ be the set of all paths obtained from $P$ by a
sequence of zero or more rotations at either endpoint. Let $R$
be the set of endpoints of paths in $\mathcal Q$ and $U=W\setminus R$.
Every vertex of $R$ is attainable, so $|U|\ge3$. Two vertices are
{\it compatible} if they are the endpoints of a path in $\mathcal Q$.
For $u\in R$, let $C(u)$ be the set of vertices compatible with $u$.
We use the notation
$$
 r=|R|,\quad e=e(G[R]),\quad t=e(P[R]),\quad
 d_R(u)=|N_G(u)\cap R|,\quad D=\max_{u\in R}d_R(u).
$$
For any $(u,v)$-path $Q\in\mathcal Q$, orient $Q$ from $u$ to $v$.
The predecessors of the neighbors of $u$ on $Q$ belong to $C(v)$,
and the successors of the neighbors of $v$ belong to $C(u)$.
Indeed, these are precisely the endpoints obtained by one rotation
at $u$ and at $v$, respectively, with the other endpoint fixed.
Thus $|C(u)|\ge d$ for every $u\in R$. As $C(u)$ is disjoint from
$\{u\}\cup N_G(u)$, we have
$$
 r\ge d+1,\qquad D\le r-d-1. \eqno(1)
$$

In a nontrivial rotation, the deleted edge and the added edge have
a common endpoint, and their other endpoints belong to $R$. Thus
$e(Q[R])=t$ and $Q[U]=P[U]$ for every $Q\in\mathcal Q$. Since
$Q[R]$ has $r-t$ components and both endpoints of $Q$ lie in $R$,
$P[U]$ has $g=r-t-1$ components. We call these components
{\it intervals} and regard the unique vertex of an interval of
order one as both its first and its last vertex.
The first and last vertices of an interval are taken in the order
in which they occur on the oriented path under consideration.

If $w\in U$ has a neighbor $u\in R$, choose $Q\in\mathcal Q$
with initial vertex $u$. The predecessor of $w$ on $Q$ belongs
to $R$, so $w$ is an endpoint of an interval. Since no vertex
of $R$ has a neighbor outside $W$, the set of interval endpoints
separates $R$ from $V(G)\setminus W$. By $3$-connectivity,
$2g\ge3$, so $g\ge2$.

For an oriented $(u,v)$-path $Q\in\mathcal Q$, write each edge
$ab$ of $Q$ with $a$ preceding $b$. Define
$$
\begin{aligned}
 A_Q&=\{ab\in E(Q)\mid b\in N_G(u)\cap R\},\\
 B_Q&=\{ab\in E(Q)\mid a\in N_G(v)\cap R\}.
\end{aligned}
$$
If $ab\in A_Q$, then $a\in C(v)$, so $a\in R$ and $av\notin E(G)$.
Similarly, if $ab\in B_Q$, then $b\in C(u)$. Thus $A_Q$ and $B_Q$
are disjoint subsets of $E(Q[R])$. It follows that
$$
 d_R(u)+d_R(v)=|A_Q|+|B_Q|\le t, \eqno(2)
$$
with equality if and only if $E(Q[R])=A_Q\cup B_Q$.

Let $\sigma=\sum_{w\in R\setminus\{x,y\}}(d_G(w)-d)$.
Let $J$ be the number of incidences of inner chords of $P$ with
vertices of $U$, and let $h$ be the number of edges of $P[R]$
incident with $x$ or $y$. Counting incidences of chords of $P$
with vertices of $R\setminus\{x,y\}$ gives
$$
\begin{aligned}
(r-2)(d-2)+\sigma
 &=2m-J+d_R(x)+d_R(y)-h\\
 &\le m+e-t\le T+e-t.
\end{aligned}\eqno(3)
$$
Indeed, the inner chords contribute $2m-J$ incidences and the
boundary chords contribute $d_R(x)+d_R(y)-h$. Each inner chord
contributes at most one incidence unless both endpoints belong to
$R$, and each boundary chord contributes zero unless both endpoints
belong to $R$. There are exactly $e-t$ chords with both endpoints
in $R$.

We prove that $r=d+1$. Suppose $r>d+1$. Choose $u\in R$ with
$d_R(u)=D$ and a set $S\subseteq C(u)$ of cardinality $d$.
By (2), $d_R(v)\le t-D$ for every $v\in S$. Applying this bound
to two vertices of $S$ and the bound $D$ to all other vertices of
$R$ gives $2e\le2(t-D)+(r-2)D$. Together with (1) and (3) this yields
$$
 2(d-2)(r-d-1)\le2(e-t)\le(r-4)D\le(r-4)(r-d-1).
$$
Thus $r=2d+a$ for an integer $a\ge0$. The first two inequalities
also give $(r-4)(D-d+1)\ge(d-3)a$.

{\it Subcase 2.1. $t<2d$.}
Let
$$
 \varepsilon=\sum_{v\in S}(t-D-d_R(v))+
     \sum_{v\in R\setminus S}(D-d_R(v)).
$$
Since $|R\setminus S|=d+a$ and each summand is nonnegative, we have
$$
 \varepsilon=d(t-D)+(d+a)D-2e=dt+aD-2e\ge0.
$$
Substituting $t=r-g-1$ in (3) gives
$$
 0\le \varepsilon+2\sigma\le 2a-(d-2)(g-1)+a(D-d)
 \le\min\{a,2\}+a(D-d),\eqno(4)
$$
where the last inequality uses $d\ge4$ and $g=2d+a-t-1\ge\max\{2,a\}$.
If $a=0$, then (4) gives
$0\le\varepsilon+2\sigma\le -(d-2)(g-1)<0$, a contradiction.
Thus $a>0$, so
$(r-4)(D-d+1)\ge(d-3)a>0$ gives $D\ge d$.
By (2), at most one of $x$ and $y$ has $R$-degree greater than $d$.
Thus their combined positive excess over $d$ is at most $D-d$.
For the vertices
$w\in R\setminus\{x,y\}$, the sum of the positive excesses
$\max\{0,d_R(w)-d\}$ is at most $\sigma$, since $d_R(w)\le d_G(w)$.
Consequently,
$$
 \sum_{v\in R\setminus S}d_R(v)\le D+(d+a-1)d+\sigma,
$$
and hence $\varepsilon\ge(d+a-1)(D-d)-\sigma$. Combining this with (4)
yields $(d-1)(D-d)+\sigma\le2$, whence $D=d$.

Let $Z=\{w\in R\mid d_R(w)=d\}$ and
$Z_0=\{w\in Z\setminus\{x,y\}\mid d_G(w)=d\}$.
By (2), no two vertices of $Z$ are compatible, so $S\cap Z=\varnothing$
and at most one of $x,y$ belongs to $Z$. Every vertex of
$R\setminus(S\cup Z)$ contributes at least one to $\varepsilon$, and every
vertex of $Z\setminus(Z_0\cup\{x,y\})$ contributes at least one to
$\sigma$. Hence (4) gives
$$
 |Z|\ge d+a-\varepsilon\ge d,\qquad |Z\setminus Z_0|\le1+\sigma\le2.
$$

For any $u\in Z$ and any $d$-element subset $S$ of $C(u)$, the
value of $\varepsilon=dt+ad-2e$ is the same. Since $\varepsilon\le2<d$, some $v\in S$
satisfies $d_R(v)=t-d$. Choose a $(u,v)$-path $Q\in\mathcal Q$.
Equality holds in (2), so $E(Q[R])=A_Q\cup B_Q$. For
$w\in Z_0\setminus\{u\}$, let $p$ be its predecessor on $Q$.
Since $d_R(w)=d_G(w)$, we have $pw\in E(Q[R])$. As $w\notin C(u)$,
we have $pw\notin B_Q$. Thus $pw\in A_Q$, so $uw\in E(G)$.
This proves that every vertex of $Z_0$ is adjacent to every other
vertex of $Z$. If $|Z|\ge d+1$, then $N_G(w)\subseteq Z$ for every
$w\in Z_0$. Deleting the at most two vertices of $Z\setminus Z_0$
would separate $Z_0$ from $V(G)\setminus W$, a contradiction.

Hence $|Z|=d$. For any $u\in Z$ and any $d$-element subset $S$
of $C(u)$, the $a$ vertices of $R\setminus(S\cup Z)$ contribute
at least $a$ to $\varepsilon$. Since $\varepsilon+2\sigma\le a$ by (4), it follows that
$\sigma=0$ and $d_R(v)=t-d$ for every $v\in S$. Now
$|Z\setminus Z_0|\le1$, so $Z$ is a clique. Choose $u\in Z$ with
$Z\setminus\{u\}\subseteq Z_0$, and choose $S$ as above.
Each of the other $d-1$ vertices of $Z$ has exactly one neighbor in
$R\setminus Z$. Since $S\cap N_G(u)=\varnothing$ and $|S|=d$,
some $v\in S$ has no neighbor in $Z$.

Choose a $(u,v)$-path $Q\in\mathcal Q$, let $z$ be the last
vertex of $Z$ on $Q$, and let $w$ be its successor. For each
$q\in Z\setminus\{u\}$, the edge from $q$ to its successor on $Q$
belongs to $E(Q[R])$ since $q\in Z_0$. It belongs to $A_Q$ since
equality holds in (2) and $v$ has no neighbor in $Z$. In particular,
$w\in R\setminus Z$.

For $q\in Z\setminus\{z\}$, write $Q=D_1D_2$, where $D_1$ is the
$(u,q)$-subpath of $Q$ and $D_2$ starts at the successor $q^+$ of $q$.
Then $uq^+\in E(G)$ by the preceding paragraph if $q\ne u$, and
$uq^+\in E(Q)$ if $q=u$. Rotating $Q$ at $u$ about $q^+$ gives
the $(q,v)$-path $Q_q=\overline{D_1}\,D_2$. Since $zw$ is an edge
of $D_2$, it occurs in the same order on $Q_q$. Again
$d_R(q)+d_R(v)=t$, and $zv\notin E(G)$, so $zw\in A_{Q_q}$.
Hence $qw\in E(G)$ for every $q\in Z\setminus\{z\}$. Together
with $zw\in E(G)$ this gives $d_R(w)\ge d$, contrary to $w\notin Z$.

{\it Subcase 2.2. $t\ge2d$.}
Substitute $r=t+g+1$ in the equality in (3). Since $m\le T$,
$\sigma\ge0$ and $d_R(x)+d_R(y)\le t$ by (2), we obtain
$$
\begin{aligned}
 &(d-3)(t-2d)+(d-2)(g-1)+h+J\\
 &\qquad=4-2(T-m)-\sigma-\bigl(t-d_R(x)-d_R(y)\bigr)\le4.
\end{aligned}\eqno(5)
$$
Thus $g\le3$. Whenever equality holds in (5), we have
$d_R(x)+d_R(y)=t$, and hence $E(P[R])=A_P\cup B_P$.

Suppose $Q=u w\cdots v\in\mathcal Q$, where $w\in U$ has a
neighbor $z\notin W$. Then $Q'=z w\cdots v$ is a detour of $G$
with vertex set $(W\setminus\{u\})\cup\{z\}$. Consequently
$N_G(z)\subseteq W$, and in fact $N_G(z)\subseteq U$ since all
vertices of $R$ are attainable. At most $g$ neighbors of $z$
are first vertices of intervals on $Q$. For each other neighbor
$b$ of $z$, let $p$ be its predecessor on $Q$. Then $p$ and $b$
belong to the same interval, which has order at least two.
The vertex $w$ is first in its interval, and $b$ was chosen outside
the set of first vertices. Thus $b\ne w$, so $p$ is also the
predecessor of $b$ on $Q'$.
Write $Q'=D_1bD_2$, where $D_1$ ends at $p$. Rotation at $z$
about $b$ gives the detour $\overline{D_1}\,bD_2$ with endpoints
$p$ and $v$. Thus $pu,pv\notin E(G)$, since $u$ is outside this
detour and its endpoints are nonadjacent. Also
$N_G(p)\subseteq W\cup\{z\}$. If $pz\in E(G)$, replacing $pb$ by
$pzb$ in $Q$ gives a longer path. Hence $d_H(p)=d_G(p)\ge d$.
Distinct choices of $b$ give at least $d-g$ distinct such vertices $p$.

If $Q=P$ or $Q$ is the reverse of $P$, none of these vertices
$p$ is adjacent to $x$ or $y$. Each therefore contributes at
least $d-2$ to $J$, giving
$$
 (d-2)(g-1)+J\ge(d-2)(d-1)>4,
$$
contrary to (5). Hence each of the $2-h$ vertices of $U$ adjacent
on $P$ to an endpoint of $P$ has all its neighbors in $W$.
At most one boundary chord is incident with each such vertex,
so each contributes at least $d-3$ to $J$. Thus $h+J\ge2$.
Since $d\ge4$, $g\ge2$ and $t\ge2d$, (5) implies
$$
 d=4,\qquad g=2,\qquad t=8,\qquad h+J=2,
$$
and equality holds in (5).

As $J=2-h$, each of these $2-h$ vertices is incident with exactly
one inner chord and one boundary chord. For example, if
$P=xw\cdots y$ with $w\in U$, then $wy\in E(G)$. A rotation at
$y$ about $w$ shows that the successor of $w$ on $P$ belongs to
$R$. Thus $\{w\}$ is an interval. The same argument applies at $y$.
It follows that no inner chord of $P$ is incident with a vertex
of an interval of order at least two. Moreover, only the first
vertex of such an interval can be adjacent to $x$, since the
predecessor of every neighbor of $x$ on $P$ lies in $R$.
Similarly, only its last vertex can be adjacent to $y$.
Consequently every vertex of such an interval has degree at most
three in $H$ and has a neighbor outside $W$.

No path in $\mathcal Q$ can have its second vertex in an interval
of order at least two. Otherwise the argument with $Q'$ would
give at least $d-g=2$ vertices in such intervals having degree
at least four in $H$. Let $b$ be an endpoint of such an interval.
Since $Q[U]=P[U]$, exactly one neighbor of $b$ on each path
$Q\in\mathcal Q$ belongs to $R$. If $N_G(b)\cap R=\{s\}$, then
$b$ would be the second vertex of any path in $\mathcal Q$
with initial vertex $s$. Hence $|N_G(b)\cap R|\ge2$.

Since $g=2$ and $|U|\ge3$, at least one interval has order at
least two. Reversing $P$ and interchanging $x,y$ if necessary,
we may assume that the first interval $I$ has order at least two.
Write
$$
 P=a_1\cdots a_s\,I\,b_1\cdots b_\ell,\qquad
 a_1=x,\quad b_\ell=y,
$$
where $a_1,\ldots,a_s\in R$. Let $w,w'$ be the first and last
vertices of $I$, respectively. Each has at least two neighbors
in $R$ and is incident with no inner chord. Hence
$xw,yw'\in E(G)$.

If $ya_i\in E(G)$ for some $1\le i\le s$, a rotation at $y$
about $a_i$ would give the path
$$
 a_1\cdots a_i\,b_\ell\cdots b_1\,\overline I\,a_s\cdots a_{i+1},
$$
where the last sequence is empty if $i=s$.
If $i=s$, then $w\in U$ is an endpoint of the resulting path, a
contradiction. If $i<s$, the predecessor of $w$ lies in $U$, since
$|I|\ge2$. Since $xw\in E(G)$, rotating this path at $x$ about $w$
makes this predecessor an endpoint, again a contradiction.
Hence $ya_i\notin E(G)$
for $1\le i\le s$. Since
$E(P[R])=A_P\cup B_P$, we have $a_i a_{i+1}\in A_P$ for $i<s$.
Consequently $xa_{i+1}\in E(G)$ for $i<s$. Rotating $P$ at $x$
about $a_{i+1}$ if $i<s$, and about $w$ if $i=s$, gives
$$
 Q_i=a_i\cdots a_1\,a_{i+1}\cdots a_s\,I\,b_1\cdots b_\ell
 \quad(1\le i\le s),
$$
where $a_{i+1}\cdots a_s$ is empty if $i=s$.

If $a_i b_j\in E(G)$, rotating $Q_i$ at $a_i$ about $b_j$
would reverse $I$ and preserve the endpoint $y$. The successor
of $w'$ would then belong to $U$. A rotation at $y$ about $w'$
would make this successor an endpoint of a path in $\mathcal Q$,
a contradiction. Also, $a_i$ has no neighbor in $V(I)\setminus\{w\}$,
since the predecessor of any such neighbor on $Q_i$ belongs to
$U$. As no vertex of $R$ has a neighbor outside $W$, deleting
$w$ separates $\{a_1,\ldots,a_s\}$ from $y$, contrary to
$3$-connectivity.

We have proved that $r=d+1$. By (1), $R$ is independent.
Since $|C(u)|\ge d$, we have $C(u)=R\setminus\{u\}$ for all $u\in R$.
On any $(u,v)$-path $Q\in\mathcal Q$, the predecessor of each
neighbor of $u$ belongs to $R$. Exactly $d$ vertices of $R$
have a successor on $Q$, and $d_G(u)\ge d$. Thus the neighbors
of $u$ are precisely the successors of the vertices of
$R\setminus\{v\}$ on $Q$. Similarly, the neighbors of $v$ are
precisely the predecessors of the vertices of $R\setminus\{u\}$.

If $w$ is an endpoint of an interval of order at least two, then
exactly one of its two neighbors on $Q$ lies in $R$. Hence $w$ is
adjacent to exactly one of $u,v$ for every pair of distinct
vertices $u,v\in R$. This is impossible, since among any three
vertices of $R$ two are either both adjacent or both nonadjacent
to $w$. Thus all intervals have order one, so $P$ alternates
between $R$ and $U$ and $|U|=d$. Since $R$ is independent and
$\delta(G)=d$, we have $N_G(u)=U$ for all $u\in R$. The edges
between $U$ and
$R\setminus\{x,y\}$ include $2d-2$ path edges and
$d(d-1)-(2d-2)=T$ inner chords. Any edge of $G[U]$ would be an
additional inner chord. Thus $U$ is independent and $H\cong K_{d,d+1}$.

In both cases let $A=\{a_1,\ldots,a_d\}$ and $B=\{b_1,\ldots,b_{d+1}\}$
be the partite sets of $H$. All vertices of $B$ are attainable,
so every neighbor in $W$ of a vertex outside $W$ belongs to $A$.
If some component of $G-W$ had order at least two, it would
contain an edge $z'z$ with $z$ adjacent to a vertex of $A$, say
$a_1$. Then
$$
 z'za_1b_1a_2b_2\cdots a_db_d
$$
would be a path of order $2d+2>|W|$, a contradiction.
Thus $G-W$ is edgeless. Since $\delta(G)=d=|A|$, every vertex
outside $W$ is adjacent to every vertex of $A$. Hence $G\cong K_{d,n-d}$.

Conversely, for $n\ge2d+2$, $K_{d,n-d}$ is $d$-connected with
minimum degree $d$. Every detour has order $2d+1<n$ by alternation,
and its internal vertices induce $K_{d,d-1}$. Thus every detour has
exactly $d(d-1)-(2d-2)=T$ inner chords. \hfill$\Box$

{\bf Proof of Theorem 1.}
Let $A$ and $B$ be as in Remark 1 following Theorem 1.
If $n\ge2d+2$, the constructions in the proofs of Lemmas 5 and 6
show that both traceable and nontraceable $3$-connected graphs
of order $n$ and minimum degree $d$ exist. By these lemmas,
the respective minima are $B$ and $A$.
If $n\le2d+1$, every such graph is traceable by Lemma 6,
so $f(d,n)=B<A$ by Lemma 5 and the remark.
Thus $f(d,n)=\min\{A,B\}$ in either case. \hfill$\Box$

{\bf Proof of Theorem 2.}
Since $\delta(G)\ge3$ and each endpoint of a nontrivial
induced path has exactly one neighbor on the path, each
endpoint has at least two neighbors outside the path.
Hence $\ido(G)\le n-2$. If $\ido(G)=n-2$, let
$Q=u_1\cdots u_{n-2}$ be an induced detour and let
$V(G)\setminus V(Q)=\{x,y\}$. Both $u_1$ and $u_{n-2}$ are
adjacent to $x$ and $y$. Hence $xu_1\cdots u_{n-2}y$ is a
Hamilton path without inner chords.

Conversely, let $P=v_1\cdots v_p$ be a detour without inner chords,
where $v_1=x$ and $v_p=y$. Since $N_G(x)\subseteq V(P)$ and
$d_G(x)\ge3$, there is a least index $k$ with $3\le k\le p-1$
and $xv_k\in E(G)$. A rotation of $P$ at $x$ about $v_k$ gives
the detour
$$
 P'=v_{k-1}v_{k-2}\cdots v_1\,v_kv_{k+1}\cdots v_p.
$$
Thus $N_G(v_{k-1})\subseteq V(P)$. By the minimality of $k$
and the absence of inner chords, the only possible chord of $P$
incident with $v_{k-1}$ is $v_{k-1}y$. Since $d_G(v_{k-1})\ge3$,
this edge exists. Hence $P'+v_{k-1}y$ is a cycle with vertex set
$V(P)$. This cycle is spanning, since otherwise $G$ would contain
a path of order $p+1$. Thus $G$ is Hamiltonian and $Q=G-\{x,y\}$
is an induced path of order $n-2$, giving $\ido(G)=n-2$.

The endpoints $a,b$ of $Q$ are adjacent to both $x$ and $y$
and have degree three. Thus $\delta(G)=3$. The cycles
$xv_2\cdots v_{p-1}x$ and $yv_2\cdots v_{p-1}y$ are Hamilton
cycles of $G-y$ and $G-x$, respectively. Hence any vertex cut
of cardinality two is a subset of $V(Q)$. There are three
internally disjoint
$(x,y)$-paths. Two of them are $xay$ and $xby$. If $xy\in E(G)$,
the third is the edge $xy$. Otherwise, by the minimum degree
condition, $x$ and $y$ have neighbors $s$ and $t$, respectively,
in $Q-\{a,b\}$. The $(s,t)$-subpath of $Q$ together with $xs$
and $ty$ gives the third path, which is $xsy$ if $s=t$.
Thus deleting any two vertices of $Q$ leaves $x$ and $y$ in
the same component. Every remaining vertex of $Q$ is adjacent
to at least one of $x,y$ since $\delta(G)\ge3$ and $Q$ is induced.
As $G$ is Hamiltonian, it has no cut vertex. Consequently
$\kappa(G)=\delta(G)=3$. \hfill$\Box$

{\bf Proof of Theorems 3 and 4.}
Let $Q=u_1\cdots u_q$ be an induced detour and let
$$
 A=N_G(u_1)\setminus V(Q),\qquad B=N_G(u_q)\setminus V(Q).
$$
Since $\delta(G)\ge2$, both sets are nonempty. For any $a\in A$,
the path $au_1\cdots u_q$ has order $q+1$, so $p\ge q+1$.
Deleting both endpoints of a detour without inner chords leaves
an induced path of order $p-2$. Thus $p\le q+2$ is necessary for
the existence of such a detour.
When $p=q+2$, a detour without inner chords exists if and only if
there is an induced detour $Q=u_1\cdots u_q$ for which the sets $A,B$
defined above contain distinct representatives $a\in A$ and $b\in B$.
Indeed, the two deleted endpoints give such representatives for the
induced detour obtained by deletion. Conversely, $au_1\cdots u_qb$
has order $p$ and its internal vertices induce $Q$.

Suppose $p\le q+2$ and, for the fixed induced detour $Q$, there
are no distinct vertices $a\in A$ and $b\in B$. Then
$A=B=\{z\}$ for some vertex $z$, and $C=zu_1\cdots u_qz$ is
a cycle of order $q+1$. If a component of $G-V(C)$ had order
at least two, it would contain an edge $rs$ with $s$ adjacent
to a vertex $c_1$ of $C$. Writing $C=c_1\cdots c_{q+1}c_1$,
we obtain a path $rsc_1\cdots c_{q+1}$ of order $q+3>p$.
Thus $G-V(C)$ is edgeless and each vertex outside $C$ has at
least two neighbors on $C$. Deleting any vertex of $G$ leaves
a connected subgraph of $C$ to which every remaining vertex
outside $C$ is adjacent. Hence $\kappa(G)\ge2$.

If $\kappa(G)=1$ and $p\le q+2$, there must therefore be distinct
vertices $a\in A$ and $b\in B$. The path $au_1\cdots u_qb$
implies $p=q+2$ and is a detour without inner chords.
Thus $p\ge q+2$, with equality if and only if $G$ has a detour
without inner chords. This proves Theorem 4.

Now let $\kappa(G)=2$. If $G$ has a detour without inner chords,
then $\delta(G)=2$, since otherwise Theorem 2 gives $\kappa(G)=3$.

Case 1. $p=q+1$.

For any $a\in A$, the path $au_1\cdots u_q$ is a detour without
inner chords. As $p<q+2$, we must have $A=B=\{z\}$. The cycle
$C=zu_1\cdots u_qz$ has order $p$ and is spanning, since a
nonspanning cycle of order $p$ would imply the existence of a path
of order $p+1$. As $Q$ is induced, every chord of $C$ is incident
with $z$. Conversely, in a graph obtained from a cycle by adding
only chords incident with $z$, deleting $z$ leaves an induced path
of order $p-1$, so $q=p-1$. The spanning cycle gives $\kappa(G)\ge2$,
and the two neighbors of $z$ on the cycle have degree two, so
$\kappa(G)=2$.

Case 2. $p=q+2$.

If condition {\rm (ii)} holds, choose $Q$ satisfying it and define
$A,B$ as above. Then either $\max\{|A|,|B|\}\ge2$ or
$A\cap B=\varnothing$. In either case there exist distinct vertices
$a\in A$ and $b\in B$, so $au_1\cdots u_qb$ is a detour without
inner chords. Conversely, suppose
$xv_1\cdots v_qy$ is a detour without inner chords. Then
$v_1\cdots v_q$ is an induced detour.
If either endpoint has degree at least three, {\rm (ii)} holds. We may
therefore assume that both endpoints have degree two. Then
$$
 N_G(v_1)=\{x,v_2\},\qquad N_G(v_q)=\{v_{q-1},y\}.
$$
If $q=2$, then $xv_1v_2$ is induced. If $q=3$, a shortest
$(v_1,v_3)$-path in the connected graph $G-v_2$ is induced in $G$
and must start with $v_1x$ and end with $yv_3$. In either case
we obtain an induced path of order greater than $q$.
Thus $q\ge4$ in this case,
and the displayed neighborhoods show that $v_1,v_q$ are nonadjacent
and have no common neighbor. Their distance is therefore at least
three. \hfill$\Box$

\section*{\normalsize Declaration of AI Use}

ChatGPT was used to assist in developing and checking the proofs. The author independently verified all mathematical arguments,
wrote the paper, and takes full responsibility for its content.

\end{document}